\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb}
\usepackage[margin=24mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Rooted Structural Proof of the 36-Vertex Ramsey Upper Bound},pdfauthor={Mite Wang}}
\title{A Rooted Structural Proof of the\\36-Vertex Ramsey Upper Bound}
\author{Mite Wang\\\small Independent Researcher, China}
\date{Preprint v1.0 --- 23 December 2026}
\begin{document}
\maketitle
\begin{abstract}
The Ramsey number \(R(3,9)=36\) is already known. This paper presents an alternative structural proof of the upper bound \(R(3,9)\le36\), in which the 36-vertex argument requires no computer-assisted search or enumeration. From six explicitly stated lower-order bounds, a local skeleton and label-capacity argument forces exactly four singleton labels at every root of the same hypothetical counterexample. This determines 658 rooted directed closed walks of length five at each vertex, hence 23,688 in total, contrary to divisibility by five under cyclic rotation. Some established input bounds have computational origins, but the main argument itself is entirely combinatorial. The implication from these stated inputs was verified in Lean.
\end{abstract}

\section*{Statement, scope, and previous work}
The red edges form a simple undirected graph; a black edge joins different vertices not joined in red. A black \(k\)-set is an independent set of \(k\) vertices in the red graph. Write \(e(3,7,n)\) for the minimum red edge count on \(n\) vertices with no red triangle or black seven-set.

\noindent\textbf{Theorem.} Assume \(R(3,7)\le23\), \(R(3,8)\le28\), and
\[
e(3,7,19)\ge37,\quad e(3,7,20)\ge44,\quad e(3,7,21)\ge51,\quad e(3,7,22)\ge59 .
\]
Every red--black colouring on 36 vertices has a red triangle or a black nine-set. We prove only the upper bound, not the 35-vertex construction.

Graver and Yackel already forced 8-regularity, 144 red edges, and a 27-vertex induced graph with 80 red edges in a hypothetical counterexample \cite[Section~3, pp.~153--154]{gy}. Grinstead and Roberts showed that a 27/80 graph must have minimum degree at least five and one of two full-vertex configurations, then used computation to exclude them \cite[pp.~34--36, Lemmas~11--13 and Theorem~2]{gr}. Their Section~2 describes the reconstruction algorithm; p.~39 records an estimated 25,000 seconds and \(5\times10^{10}\) instructions on a Honeywell Level 66. Duggan gives a later reconstruction of the route \cite[Chapter~7]{duggan}. Li et al.\ verified a SAT+CAS exclusion of the same 27/80 target \cite[Section~7, Lemma~1 and Section~8.3]{sat}. The public Lean route at Left to Solve also starts with the 27/80 reduction, then reduces to the 21-vertex cases with 51 or 52 edges. Its 51-edge subproblem verifies classification into four known graphs up to relabeling using finite certificates \cite{lean,leanh2}.

The old degree ledger for one 27/80 graph already includes the extremal degree distribution corresponding to the label counts \((4,17,6)\) \cite[pp.~34--36, Lemmas~11--12]{gr}. Here we keep the root labels on the 27-vertex subgraphs in one 36-vertex graph and force this distribution simultaneously at every root, rather than listing it as one case for a single subgraph. We obtain the contradiction in that graph and do not prove nonexistence of an arbitrary unlabelled 27/80 graph. The contribution concerns the structural proof after the classical entry point, not the original value, the regularity reduction, or priority for formalization. In their lower-order 23-vertex proof, Graver and Yackel already used the pattern of forcing the same label counts at each root and closing by cycle divisibility: every root belongs to 18 four-cycles, so \(23\cdot18\) would have to be divisible by four \cite[end of Section~1, p.~147]{gy}. The 36-vertex proof uses this idea with different \(P_5/P_6\) capacity arguments and five-cycles in place of four-cycles. The absence of a computational search refers to the 36-vertex argument, not its lower-order inputs or the checking of the Lean code.

\section*{1. Entry and root budgets}
Suppose a 36-vertex graph has no red triangle and no black nine-set. Each red neighbourhood is independent, so every red degree is at most eight. Degree at most seven leaves 28 black neighbours; by \(R(3,8)\le28\) a black eight-set among them extends to a black nine-set with the root. Thus the red graph is 8-regular.

For each root \(a\), let \(F_a\) be the induced graph on its 27 black neighbours, and write \(\lambda_x=|N(a)\cap N(x)|\) for \(x\in F_a\). If \(\lambda_x=0\), the eight red neighbours of \(x\), together with \(a\), are a black nine-set. Deleting \(x\) and its \(F_a\)-neighbours leaves their common black neighbourhood on \(18+\lambda_x\) vertices. It has no black seven-set, as such a set could be extended by \(a,x\). Thus \(R(3,7)\le23\) gives \(\lambda_x\le4\).

Each member of \(N(a)\) has seven red edges to \(F_a\). Consequently \(\sum_x\lambda_x=56\), \(d_{F_a}(x)=8-\lambda_x\), and \(e(F_a)=80\). Let \(\tau_x=\sum_{y\in N_{F_a}(x)}\lambda_y\). The neighbours of \(x\) in \(F_a\) are independent, so the deletion just made removes \(\sum_{y\in N_{F_a}(x)} d_{F_a}(y)\) edges, each counted once. The remaining count is \(16+8\lambda_x+\tau_x\). The four lower-order bounds require \(\tau_x\ge13,12,11,11\) for labels \(1,2,3,4\), respectively. Writing \(b_j\) for the count of label \(j\), we obtain
\[
 \sum_x\tau_x=\sum_x(8-\lambda_x)\lambda_x=334-2b_3-6b_4,
 \qquad
 \sum_x\tau_x\ge13b_1+12b_2+11b_3+11b_4=322+b_4.
\]
Thus \(2b_3+7b_4\le12\). If \(x\) has label four, it is the only such vertex, and at most two vertices have label three. Its four red neighbours in \(F_a\) then give \(\tau_x\le10\), a contradiction. This proves the label range \(1,2,3\) at every root.

Write \(X_j=X_j(a)\) for the label-\(j\) layer and \(d_j(x)\) for the number of red neighbours of \(x\) in that layer. For \(b=b_1\), the counts \(27,56\) give \(b_3=b+2\), \(b_2=25-2b\). The retained red edge count for a label \(l\) is \(32+6l+d_3(x)-d_1(x)\). Subtracting the lower-order edge bound gives
\[
\epsilon_a(x)=d_3(x)-d_1(x)-(l-2)\ge0,\qquad
\sum_{x\in F_a}\epsilon_a(x)=8-2b. \tag{1}
\]
Indeed the aggregate difference \(\sum_x(d_3(x)-d_1(x))=5b_3-7b_1=10-2b\), and \(\sum_x(l-2)=2\).
In particular \(b\le4\) and \(X_3\) has no red isolate internally. For a label-one pair \(a,x\) let \(m(a,x)\) be the edge count in its 19 common black neighbours. Then
\[
 m(a,x)=37+\epsilon_a(x)=38+d_3(x)-d_1(x). \tag{2}
\]
No upper bound \(m\le38\) is assumed.

\section*{2. Edge skeletons and the number of singletons}
For a red edge \(uv\), put \(A=N(u)\setminus\{v\}\), \(B=N(v)\setminus\{u\}\), and let \(W\) be the other twenty vertices. The bipartite red graph between \(A\) and \(B\) is the skeleton, with \(\mu(uv)\) edges; equivalently \(\mu(uv)\) counts the undirected red four-cycles containing \(uv\). Its maximum degree is two, since \(1+d_A(y)=\lambda(u,y)\le3\) for \(y\in B\). Each side has at most one isolate (two could be added to the opposite black seven-set). The maximum matching has size at least six: on each path or even cycle the independence number is the number of vertices minus the matching number, and these add across components. Appendix A proves \(\mu\ge8\), and that equality permits only
\[
 P_4\cup 5K_2,\quad P_5\cup4K_2\cup K_1,\quad
 P_6\cup3K_2\cup2K_1. \tag{3}
\]
Here \(P_j\) is a path on \(j\) vertices.

At a root \(a\), the label of \(x\in F_a\) is its set of red neighbours in \(N(a)\). For \(p\in N(a)\), let \(t_p\) count triples containing \(p\), and let \(s_p\) indicate a singleton label \(\{p\}\). Such a singleton cannot repeat, since two copies and the other seven vertices of \(N(a)\) give a black nine-set. The seven black-side columns along \(ap\) have skeleton degree \(|L(x)|-1\), so
\[
 \mu(ap)=7+t_p-s_p,\qquad \sum_{p\in N(a)}\mu(ap)=62+2b. \tag{4}
\]
This excludes \(b=0\). If \(b=1\), all eight incident skeletons have eight edges and \(t_p=1+s_p\). Of the three triple labels, two share the unique singleton target and cannot share another target. At that target's incident edge, the corresponding same-side degree-two vertices have disjoint skeleton neighbourhoods. This is impossible in all three shapes (3): the first lacks two degree-two vertices on that side, and the others make them share the middle vertex. Thus \(b_1(a)\in\{2,3,4\}\) for each \(a\).

\section*{3. Selecting a low-singleton incident edge}
If \(b_1(a)=2\) or \(3\), there is an edge incident with \(a\) whose skeleton has eight edges and an isolate. Otherwise each singleton target \(p\) must have \(t_p\ge3\). Indeed (4) and \(\mu\ge8\) rule out \(t_p<2\), while \(t_p=2\) gives the forbidden configuration with the singleton itself an isolate.

For \(b_1=2\), the four vertices in \(X_3\) have minimum internal degree one. Three containing a high-frequency target are independent, forcing the fourth to meet all three; four occurrences are impossible. Both high-frequency targets must therefore occur on the same three leaves. The targets share those three red neighbours and \(a\), contradicting \(\lambda\le3\).

For \(b_1=3\), set \(e_{ii}=e(X_i)\). Summing (1) on \(X_1\cup X_3\) gives \(0\le2(e_{33}-e_{11}-1)\le2\). Thus \(3\le e_{33}\le4\), since five vertices have no isolates and \(e_{11}\le2\). The triangle-free possibilities are \(P_3\cup K_2\), \(P_5\), the tree with degree sequence \(3,2,1,1,1\), and the four-leaf star. The first three have respectively two, one, and two independent triples, and no independent four-set. The three high-frequency targets cannot use the same independent triple, as sharing it gives four common red neighbours with \(a\). Hence the star is forced.

The centre's three targets do not occur on any leaf, and are not singleton targets; call them private. For each private target \(c\), (4) gives \(\mu(ac)=8\) and by the assumption the skeleton has no isolate, so it is \(P_4\cup5K_2\). The centre is a degree-two vertex with the other two private targets as neighbours. One of these, say \(d\), is the other degree-two vertex, linked to a double label \(\{c,d\}\). Thus each private target pairs with exactly one of the other two; pairing is symmetric by the same double label. A 1-regular graph on three vertices is impossible. This proves the claimed incident edge selection without any preliminary exclusion of \(m=38\).

\section*{4. The four-singleton ledger and support rules}
Take a black pair \(\alpha,\beta\) with unique common red neighbour \(C\).
Put \(P=N(\alpha)\setminus\{C\}\), \(Q=N(\beta)\setminus\{C\}\), and let \(Z\) be their 19 common black neighbours. Let \(T=N(C)\cap Z\) (a black six-set) and \(U=Z\setminus T\), of size thirteen. Write \(m=e(Z)\ge37\). For \(z\in Z\) use \(L(z)=N(z)\cap P\), and for \(p\in P\) use \(R(p)=|N(p)\cap Z|\). An empty label would make \(P\cup\{\beta,z\}\) a black nine-set. Labels have size at most three, at most two in \(T\), and \(4\le R(p)\le6\). The edge counts are
\[
e(P,Q)=m-24,\qquad \sum_{z\in Z}|L(z)|=73-m . \tag{6}
\]
Indeed each \(p\in P\) has a red edge to \(\alpha\) and no red edge to another vertex of \(P\), to \(\beta\), or to \(C\). Thus \(R(p)=7-d_Q(p)\). Since \(\lambda(\beta,p)=d_Q(p)\), the label bounds on that pair give \(4\le R(p)\le6\).
The cross total follows by applying the 80-edge count at \(\alpha\) to its black neighbours \(\{\beta\}\cup Q\cup Z\): \(7+m+e(Q,Z)=80\). Since each \(q\in Q\) has seven neighbours other than \(\beta\) and meets only \(P\cup Z\) among these, \(49=e(P,Q)+e(Q,Z)\), giving (6) and its mirror.

An independent \(F\subseteq Z\) has at least \(|F|\) distinct label targets: otherwise \(F\), the unused targets in \(P\), and \(\beta\) would include a black nine-set. Vertices sharing a label target are black adjacent.
Assume now that \(T\) has four singleton and two double labels, and that \(U\) has \(q\) singleton labels. Let \(X,D,V\) be the counts of singleton, double, and triple labels on \(Z\). Comparing the singleton layer at \(\alpha\) with \(Z\) gives
\[
 q=b_1(\alpha)-1-d_1(\beta),\quad X=4+q,\quad D=m-24-2q,\quad V=39-m+q. \tag{7}
\]
Here the \(F_\alpha\)-neighbours of \(\beta\) are precisely \(Q\); inclusion of \(\beta\) itself accounts for the additional one. If \(q=3\), then \(b_1(\alpha)=4\) and \(d_1(\beta)=0\). The zero slack at \(\beta\) would force \(d_3(\beta)=-1\). Hence \(q\le2\).

For a singleton vertex \(r\), denote its target by \(p_r\). The auxiliary graph \(H\) on singleton vertices records the existence of a double label \(\{p_r,p_s\}\) by the edge \(rs\); denote the double vertex by \(D_{rs}\). A target \(a\) with no singleton has support \(S_a=\{r:\{a,p_r\}\text{ occurs}\}\), and the corresponding double is \(Y_{ar}\). Let \(W_{ab}\) be a double with two missing singleton targets.
\begin{itemize}
\item The triple \(r,s,D_{rs}\) cannot be independent with only two targets, so \(rs\) is a real red edge. Repetition of \(D_{rs}\), or of \(Y_{ar}\), also gives three independent vertices with two targets using the singleton \(r\). Three copies of a missing-target double are impossible. An absence of an edge in \(H\) does not assert a real black edge.
\item If \(rs\in H\) and \(r,s\in S_a\), the four vertices \(r,D_{rs},Y_{ar},Y_{as}\) force \(rY_{as}\) red, all other pairs being black by label overlap. Symmetrically \(sY_{ar}\) is red. If a singleton in \(S_a\) had two \(H\)-neighbours there, the two singleton neighbours and their two associated support doubles would be an independent four-set in its red neighbourhood with only three targets. Thus \(H[S_a]\) is a matching.
\item A \(W_{ab}\) is red adjacent to every \(r\in S_a\cap S_b\), or else \(r,Y_{ar},Y_{br},W_{ab}\) gives an independent four-set on three targets. If \(W_{ab}\in T\), this support intersection has no \(T\)-singleton. Two copies of \(W_{ab}\) require disjoint supports, since the two associated support doubles and two copies would otherwise be independent. Among three missing targets there are at most three missing-target doubles, since their labels all intersect and an independent four-set would be underlabelled.
\item Each \(w\in U\) has at most three red neighbours in \(T\) by \(\lambda(C,w)\le3\).
\item \(H\) contains no \(K_{2,3}\). For centres \(r,s\) and three common leaves \(i\), the quadruple \(r,s,D_{ri},D_{si}\) forces \(rD_{si}\) or \(sD_{ri}\) red. Two of these choices share an endpoint, say \(r\); its neighbourhood then contains the two corresponding leaves \(i,j\) and doubles \(D_{si},D_{sj}\), an independent four-set on three targets.
\item A triple cannot have all three targets among the \(T\)-singleton targets, since it would give an independent four-set with those singletons.
\end{itemize}

\section*{5. Six singletons and ten doubles}
Let the singleton vertices be four \(T\)-leaves and two \(U\)-centres \(r,s\), with missing target \(m_0\). Put \(S=S_{m_0}\) and \(h=e(H)\). Then \(D=h+|S|\). Each centre meets at most three leaves in \(H\), \(H\) has no \(K_{2,3}\), and \(H[S]\) is a matching.

If \(rs\notin H\), then \(h\le6\). For \(h\le3\) we have \(D\le9\); for \(h=4\), \(S\) cannot be all six. When \(h=5\), the centre degrees are two and three. A five-point support lacking a leaf retains at least three edges, while deleting one centre leaves the other with degree at least two. Neither yields a matching. For \(h=6\), the centres have two common and one private leaf each. Again no five-point support is a matching, and the four-point matchings are the four leaves, or both centres and both private leaves. These give \(D=10\).

If \(rs\in H\), triangle-freeness makes each leaf meet at most one centre, so \(h\le5\). For \(D\ge10\), \(h=4\) and \(|S|=6\) cannot work, because four edges are not a matching on six vertices. Thus \(h=5, |S|=5\); omitting a leaf still leaves four edges. One must omit the three-leaf centre, keeping the one-leaf centre and all four leaves. This gives \(D=10\). In any ten-double template, a supported centre has a \(T\)-neighbour in \(H[S]\), so \(Y_{m_0r}\) or \(Y_{m_0s}\) in \(T\) is forbidden by the copying rule. Hence \(D\le10\), and \(D\le9\) when \(T\) contains such a support double.

\section*{6. Excluding the \(P_5\) skeleton}
Suppose the \(uv\) skeleton is the path \(p_1,x_2,p_3,x_4,p_5\), four matched pairs \(c_i d_i\), and a \(B\)-isolate \(z\), with \(p_1,p_3,p_5,c_i\in A\). For the black pair \(u,z\) take \(P=A\) and \(T=B\setminus\{z\}\), with singleton vertices \(d_i\) and doubles \(x_2=\{p_1,p_3\}\), \(x_4=\{p_3,p_5\}\) (on the right we list targets).

For \(q=0\), the two \(T\) missing-target doubles prevent overlap of two pairs of supports on four singletons. Total support size is at most eight, and up to three missing-target doubles give \(D\le11\), versus \(D\ge13\) by (7).

For \(q=1\), \(D\ge11\). If the \(U\)-singleton has target \(p_3\), both supports contain it and avoid its \(h\) auxiliary \(T\)-neighbours. For missing-double multiplicity \(w\), \(D\le h+2(5-h)+w\). The case \(w=0\) gives at most ten; \(w=2\) requires disjointness. For \(w=1\), reaching eleven forces \(h=0\) and both supports full, so the double meets four \(T\)-singletons in red, impossible. If its target is an endpoint, one double is already in \(T\), so the intersection contains at most the \(U\)-singleton. The total support sizes for \(w=1,2\) are at most six and five, respectively, and \(h\le3\), again giving \(D\le10\).

For \(q=2\) we need \(D\ge9\). If the missing target is \(p_3\), both \(U\)-centres support it. Let \(e\) indicate their auxiliary edge, \(k\) count leaves adjacent to either, and \(d\) count common leaves. Then \(h=e+k+d\) and \(|S|\le6-k\), since both centres have support doubles in \(T\), which would force red edges within \(T\) if an auxiliary neighbour there were also supported. If \(e=1\), then \(d=0\) and \(D\le7\); otherwise \(d\le2\) and \(D\le8\).

If the missing target is an endpoint, name the \(U\)-centres \(r,s\) so the two \(T\)-doubles are \(Y_{m_0r},D_{rs}\). Then \(rs\in H\), \(r\in S\); if \(s\in S\) too, the centre edge fills their matching degrees and \(D\le7\). Otherwise, with auxiliary leaf counts \(k_r,k_s\), copying forces \(S\) to avoid the leaves adjacent to \(r\), and \(D\le1+k_r+k_s+5-k_r=6+k_s\le9\). Thus \(D=9,m=37,k_s=3\), and \(k_r=0\) or \(1\). Let \(j\) be the fourth leaf. For each of the three leaves \(i\) at \(s\), the quadruple \(r,i,D_{rs},D_{si}\) forces \(rD_{si}\) red (the pair \(r,i\) shares \(s\)); \(r,i,Y_{m_0r},Y_{m_0i}\) forces \(rY_{m_0i}\) red, because \(i\) and the fixed support double are both in \(T\). The singleton target, \(s\), and these six distinct doubles fill the eight red places at \(r\). If \(k_r=1\), its additional red neighbour \(j\) is impossible. If \(k_r=0\), \(j\) is supported and degree saturation makes \(rj\) black; the same quadruple with \(j\) forces a ninth red neighbour. This excludes the entire \(P_5\) case.

\section*{7. A \(P_6\) edge cannot have a low-singleton endpoint}
Let the \(uv\) skeleton be \(p_1,x_2,p_3,x_4,p_5,x_6\), three matching edges \(c_i d_i\), and isolates \(t\in A,z\in B\). Suppose \(b_1(u)\le3\), and use the black pair \(u,z\). Then \(P=A,\ Q=N(z)\setminus\{v\}\subseteq W,\ T=B\setminus\{z\},\ U=W\setminus Q\). The four \(T\)-singletons are \(x_6\) with target \(p_5\), and \(d_i\) with targets \(c_i\); its two doubles are \(x_2,x_4\). The extra singleton targets can only be \(p_1,p_3,t\).

For \(q=0\), \(x_2\) is a missing-target double in \(T\); the two corresponding supports are disjoint there. Thus the sum of the three support sizes is at most eight, and \(D\le11\), versus \(D=m-24\ge13\). This does not require \(b_1(u)\le3\), a fact used after reversing the root.

\subsection*{7.1. One extra singleton}
Here \(D=m-26\ge11\). If its target is \(t\), the \(T\) missing-target double bounds the support total by six or five for one or two missing doubles; since \(h=e(H)\le3\), this gives at most ten.

If the singleton \(r\) has target \(p_3\), let \(a=p_1,b=t\). The two \(T\)-doubles are \(Y_{ar}=x_2,D_{rj}=x_4\), with \(j=x_6\). Then \(S_a\) contains \(r\) and avoids its \(h\) auxiliary \(T\)-neighbours, so \(|S_a|\le5-h\). With zero missing doubles \(D\le10\); with two the supports are disjoint and \(D\le h+7\le10\). With one, reaching eleven requires \(S_b\) full and \(|S_a|=5-h\); since \(H[S_b]\) is a matching and \(rj\in H\), \(h=1\).

If \(r\) has target \(p_1\), let \(a=p_3,b=t,x=x_6\). The \(T\)-doubles are \(Y_{ar}=x_2,Y_{ax}=x_4\). The auxiliary edge \(rx\) is forbidden by copying into \(T\), but the black-four rule on \(r,x,Y_{ar},Y_{ax}\) forces a real red edge \(rx\) or \(rY_{ax}\), consuming one nonauxiliary hit into \(T\). Thus \(h\le2\), and \(|S_a|\le5-h\) as before. Zero or two missing doubles again fall short. One requires \(S_b\) full, hence \(h\le1\), and \(h=0\) would force the missing double to meet four \(T\)-singletons in red. So \(h=1\).

In both cases \(H\) has just the one edge, \(S_a\) consists of \(r\) and the three other leaves, \(S_b\) contains all five singletons, and there is one missing double. Thus \(D=11,m=37\). The row for \(b\) is filled by its five supports and the missing double, so all three triples avoid \(b\). No triple uses only \(T\)-singleton targets; each contains \(p_r\) or \(a\). Now (7) gives \(d_1(z)=b_1(u)-2\); (2) with \(m=37\) gives \(d_1(z)\ge1\). Consequently \(b_1(u)=3,d_1(z)=1,d_3(z)=0\). In the original root \(u\), the five \(X_3\) vertices are the two \(T\)-doubles and the three \(U\)-triples; none is in \(Q\) as \(d_3(z)=0\). But \(Y_{ar}\) is black to the other \(T\)-double and to every triple, violating the internal minimum degree of \(X_3\).

\subsection*{7.2. Two extra singletons and the missing target}
Now \(b_1(u)=3,d_1(z)=0\), so \(m\ge38\) by (2), and \(D=m-28\ge10\). Section 5 yields \(D=10,m=38,V=3\). If the missing target is \(p_1\) or \(p_3\), one of the \(T\)-doubles is a support double for a \(U\)-centre, excluded at ten doubles by Section 5. The missing target is therefore \(t\).

Write \(r,s\) for the \(U\)-singletons targeting \(p_1,p_3\), and \(x=x_6\). In \(T\) we have \(D_{rs}=x_2,D_{sx}=x_4\). The actual red edges \(rs,sx\) make \(rx\) black. In \(r,x,D_{rs},D_{sx}\), every pair other than \(rD_{sx}\) is black by these facts, label overlap, or membership in \(T\). Since there are only three targets, \(rD_{sx}\) is red. Now \(X_1(u)=\{z,r,s\}\), with only the red edge \(rs\) within it. The total slack is two, and \(m=38\) gives \(\epsilon_u(z)=1\); the red edge \(rD_{sx}\) gives \(\epsilon_u(r)\ge1\). Thus
\[
 \epsilon_u(z)=\epsilon_u(r)=1,\quad
 \epsilon_u(w)=0\ (w\notin\{z,r\}),\quad
 d_3(z)=0,\quad d_3(r)=1,\quad d_3(s)=0. \tag{8}
\]
The five \(X_3\) points have no isolates, zero slack, and exactly one red edge to \(X_1\), namely \(rD_{sx}\). Thus they have exactly three internal edges by (1), forming \(P_3\cup K_2\). Its degree-two centre is \(D_{sx}\). The two \(T\)-doubles are black adjacent, so the degree-one \(D_{rs}\) must belong to the separate \(K_2\). Denote by \(V_1,V_2\) the triples adjacent to \(D_{sx}\), and by \(V_0\) the one adjacent to \(D_{rs}\).

\subsection*{7.3. The two saturated rows}
The edge \(rs\) in \(H\) forces the ten-double \(1+3\) template of Section 5; support omits the three-leaf centre. Every triple includes one of \(p_r,p_s,t\) by the prohibition on three \(T\)-targets. The triple \(V_0\) avoids \(p_r,p_s\), so it contains \(t\) and completes that row from five to six. Thus \(V_1,V_2\) avoid \(t\); they also avoid \(p_s,p_x\) as red neighbours of \(D_{sx}\), so both contain \(p_r\). If \(r\) were the three-leaf centre, its base row would be five (its singleton and four auxiliary doubles, with no support double) and the two triples would exceed six. Therefore \(r\) is the one-leaf centre, with base row four including its support double. Its two triples fill it to six.

Let \(f_P\) count the six-point rows on the \(P\)-side and \(q_Q\) count the \(Q\)-singleton labels of points in \(U\). For the root \(z\), its singleton black neighbours are precisely the former companion \(u\), these \(q_Q\) points and the \(f_P\) row targets, because each \(p\in P\) has \(\lambda(z,p)=d_Q(p)=7-R(p)\). So \(b_1(z)=1+q_Q+f_P\). Since \(m(z,u)=38\), at least one unit of slack occurs at root \(z\), giving \(b_1(z)\le3\). The rows \(t,p_r\) give \(f_P\ge2\), so \(q_Q=0,\ f_P=2,\ b_1(z)=3\).

\subsection*{7.4. Reversing the edge via four-step walks}
Write \(w_k(a,x)\) for the number of red \(k\)-step walks. For black pairs,
\(w_3(a,x)=\tau_x=14-\lambda(a,x)+\epsilon_a(x)\), since the penultimate vertex lies in \(F_a\); summing its label counts the first intermediate vertex. For red pairs \(w_3(a,x)=15+\mu(ax)\), since the two immediate return patterns contribute \(8+8-1\), and the remaining walks give the four-cycles through \(ax\).

For \(u,z\), split a four-step walk at the first step from \(u\). The common neighbour \(v\) contributes \(15+\mu(vz)\), and the seven \(P\) terms have total label fourteen by (6) and \(m=38\). Thus \(w_4(u,z)=99+\mu(vz)+E\), where \(E=\sum_{p\in P}\epsilon_z(p)\ge0\). Splitting from \(z\), the common neighbour contributes \(15+\mu(uv)=23\); this time the seven \(Q\) terms have total label fourteen and no slack by (8), giving \(w_4(z,u)=107\). Reversing walks gives \(\mu(vz)+E=8\), hence \(\mu(vz)=8\).

The \(vz\) skeleton has isolate \(u\), and \(P_5\) has been excluded. By (3) it is a \(P_6\) with two isolates. The same black pair \(z,u\) now exchanges \(P,Q\) while keeping \(T\); the new parameter \(q\) is precisely \(q_Q=0\). The unconditional \(q=0\) exclusion at the start of Section 7 applies. This finishes the exclusion of a low-singleton endpoint of \(P_6\).

\section*{8. Saturation at every root and the divisibility contradiction}
If some root has two or three singletons, Section 3 supplies an incident eight-edge skeleton with an isolate. It must be \(P_5\) or \(P_6\) with the stated extra components. Sections 6 and 7 give the contradiction. Thus each root has \((b_1,b_2,b_3)=(4,17,6)\) and every slack in (1) is zero.

Split a five-step walk from \(a\) back to \(a\) after its second step. The term at \(a\) has no three-step return, and terms at red neighbours have no two-step walk, by triangle-freeness. At a black vertex with label \(l\) the two factors are \(l\) and \(14-l\). Thus
\[
 w_5(a,a)=4\cdot 13+17\cdot 2\cdot 12+6\cdot3\cdot11=658.
\]
A closed walk of length five in a simple triangle-free graph is a simple cycle: a repeated vertex would split it into two closed walks, one odd and shorter than five, impossible. The 23,688 rooted directed walks over all 36 vertices therefore split into orbits of size five under rotation. But five does not divide \(36\cdot658=23688\). This contradicts the assumed 36-vertex graph.

\section*{Appendix A. The eight-edge skeleton bound}
Keep the notation of Section 2. Under maximum degree two, matching size at least six, and at most one isolate on each side, a skeleton with at most seven edges is one of: six matched edges and two isolates; seven matched edges; \(P_3\) and five matched edges with one isolate; or \(P_4\) and four matched edges with two isolates. Any \(w\in W\) must hit every independent eight-set of the skeleton, or it extends that set to a black nine-set.
The six-matching case requires every outside vertex to hit an isolate, with capacity at most fourteen. For the \(P_3\) case, the isolate and the path's two leaves have total outside capacity \(7+6+6=19\), and must together hit all twenty. For the \(P_4\) case, at least six outside vertices avoid the isolates; each must then meet both ends of \(P_4\), exceeding their common-neighbour cap of three.

For seven matched pairs \((A_i,B_i)\), let \(t(w)\) count the hits of an outside vertex \(w\) on the skeleton. Then \(t(w)\le6\) by the label bound on each side, and \(\sum_W t=84\). There are \(11+t(w)\) other vertices in \(W\) black adjacent to \(w\). Each must hit the opposite member of a pair hit by \(w\), or the two can extend a choice of one vertex from every matched pair to a black nine-set. Each opposite member has six outside neighbours, so \(11+t(w)\le6t(w)\), hence \(t(w)\ge3\).

There are \(128\) choices of one vertex from each pair. Let \(C_w\) be the choices avoiding all hits of \(w\), of size \(2^{7-t(w)}\). Any nonempty overlap \(C_w\cap C_{w'}\) forces \(ww'\) red; no triple overlap is possible. Moreover two such outside vertices cannot hit the same pair: if they hit its same vertex, that is a common red neighbour of a red pair, and if they hit opposite vertices, overlap is impossible. The only nonempty intersections have hit counts \(3,3\) or \(3,4\), and sizes two or one. Let \(n_j\) count outside vertices with \(t=j\), and \(E_{33},E_{34}\) count those intersecting pairs. A vertex with three hits has five red neighbours in \(W\), so \(2E_{33}+E_{34}\le5n_3\). The equations for twenty vertices and 84 hits yield \(n_4=16-2n_3+n_6\) and
\[
 |\bigcup_w C_w|\ge144+4n_3+2n_6-5n_3
 \ge136+\tfrac32n_6>128,
\]
a contradiction. This proves \(\mu\ge8\).

With eight edges, the possible component shapes, in addition to (3), are
\[
 2P_3\cup4K_2,\quad P_3\cup P_4\cup3K_2\cup K_1,\quad
 2P_4\cup2K_2\cup2K_1,\quad C_4\cup4K_2\cup2K_1 .
\]
Indeed with zero, one, or two isolates, the degree-two count is two, three, or four, respectively; allocating them to paths and even cycles with matching size at least six and balanced sides gives the list.

In the two-\(P_3\) case every outside vertex must hit at least one of their four leaves. A centre has five outside neighbours that avoid its own leaves by triangle-freeness, so these must hit the other two leaves. The other leaves share a side with that centre, so each has at most two common outside neighbours with it, a contradiction.

For \(P_3\cup P_4\), let \(p,q\) be the \(P_3\) leaves, \(h\) its centre, and \(t\) the isolate on the side of \(h\). Let \(r,s\) be the \(P_4\) ends, \(T_y=N(y)\cap W\) and \(D=T_r\cap T_s\). Every outside vertex belongs to \(T_t\cup T_p\cup T_q\cup D\). The label lower bound gives \(T_t\cap T_p\ne\varnothing\) and \(T_t\cap T_q\ne\varnothing\) (the skeleton isolate has no opposite-side neighbour and the two roots are not shared between opposite sides). Hence
\[
20\le |T_t\cup T_p\cup T_q|+|D|\le7+6+6-1-1+3=20.
\]
All inequalities are equalities, so \(D\) has size three and is disjoint from the other sets. The five outside neighbours of \(h\) avoid \(T_p,T_q\) and meet \(T_t\) in at most two, sharing their side root. They must contain \(D\), so \(h\) and the same-side end of the \(P_4\) have four common red neighbours, a contradiction.

For two \(P_4\)'s the two isolates each have seven outside neighbours, with intersection at least one by the label lower bound. At least seven outside vertices avoid both. Each must meet both ends of at least one path, whose two capacities sum to at most six. For \(C_4\), a vertex cannot hit both sides of the cycle, nor both ends of a matched edge. A vertex avoiding both isolates therefore avoids one independent eight-set of the skeleton. This excludes the four extra shapes.

\section*{Inputs and formalized scope}
Graver--Yackel prove \(R(3,7)\le23\) \cite[end of Section~1, p.~147, and Appendix~A]{gy} and give the 20-vertex bound 44 and the weaker 22-vertex bound 59 \cite[Section~3, equations (6) and (8)]{gy}. We use 59, not the exact value 60. The \(R(3,8)\le28\) input is McKay--Zhang's computational result \cite{mz}. For 37 and 51 see Grinstead--Roberts \cite[pp.~33--34, Lemmas~8 and~10]{gr}, which explicitly use the algorithms in Section~2. Both values are also recorded in the catalogues \cite[Section~4.3, Table~VI]{rk} and \cite[Section~4, Table~3; Appendix~1, Table~12]{gor}. The latter records the exact values at orders 19--22 as 37, 44, 51 and 60; our fourth hypothesis uses only 59.

The Lean 4.30.0 theorem
\par\noindent\texttt{R39DoubleLedger.}\\
\texttt{actual\_no\_36\_from\_published\_bounds}
makes the lower-order Ramsey bounds and all four edge bounds explicit. It uses only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; the lower-order hypotheses are not reproved in the current project. \par\noindent\textbf{Code availability.} The companion Lean source contains 143 verified local modules, with a pinned Mathlib revision and replay instructions. \par\noindent\href{https://github.com/mandolin/mandolin-maths-r39-structural-lean/commit/acd4a2dd157b9d81c8c65e79fb1d76ec179fa03d}{\underline{GitHub Lean source}}\quad (fixed commit \texttt{acd4a2d}).
\par\noindent\textbf{Illustrated companion.} A step-by-step illustrated explanation with provenance for mathematical terms and sources is to accompany this preprint: \href{https://mandolin.github.io/mandolin-maths-base/ramsey/r39/illustrated-proofs.html}{\underline{English}} and \href{https://mandolin.github.io/mandolin-maths-base/zh/ramsey/r39/illustrated-proofs.html}{\underline{Chinese}}.

\end{document}